\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.02in,headheight=14pt,footskip=29pt]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{enumitem,microtype,xcolor}
\definecolor{linkblue}{HTML}{194E75}
\usepackage[colorlinks,linkcolor=linkblue,citecolor=linkblue,urlcolor=linkblue,
  pdftitle={Computational Secret Sharing for Monotone Circuits Implies One-Way Functions},
  pdfauthor={Shahram Khazaei and Xuyang Peng}]{hyperref}
\usepackage{bookmark}
\setlist{leftmargin=*,itemsep=.25em,topsep=.4em}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\mP}{\mathsf{mP}}
\newcommand{\monP}{\mathsf{P}\cap\mathsf{Mon}}
\newcommand{\CSS}{\mathsf{CSS}}
\newcommand{\OWF}{\mathsf{OWF}}
\newcommand{\Share}{\mathsf{Share}}
\newcommand{\Rec}{\mathsf{Rec}}
\newcommand{\TV}{\mathrm{TV}}
\newcommand{\eps}{\varepsilon}
\newcommand{\E}{\mathbb E}
\newcommand{\bits}{\{0,1\}}
\newcommand{\concat}{\mathbin{\|}}
\newcommand{\comp}[1]{{#1}^{\mathrm c}}
\newcommand{\binent}{h_2}
\newcommand{\leanrepo}{\url{https://github.com/Galuisss/ss-owf-lean}}
\newcommand{\sourceurl}[2]{\href{https://github.com/valeriocini/superpolynomial-secret-sharing/blob/0afb1629265b2bd8fa0063ff6da7ab46b3b2e037/Words/#1.lean}{#2}}
\title{\vspace{-1.25em}\LARGE\bfseries Computational Secret Sharing for Monotone Circuits\\[3pt]
Implies One-Way Functions}
\author{Shahram Khazaei \and Xuyang Peng}
\date{}
\begin{document}
\maketitle
\vspace{-2.5em}

\begin{abstract}
We prove that efficient computational secret sharing for all
P-uniform polynomial-size monotone circuits is equivalent to the
existence of one-way functions. For necessity, it suffices to share
one bit for a single explicit family. Each input is relevant, the
circuits have \(n+o(n)\) binary gates, and the dealer may publish
arbitrary polynomial-length information. We allow negligible
reconstruction error and require privacy only against static
adversaries.

Our main construction separates the intersecting words of
B{\l}asiok, Champion, Cini, Lou and Malavolta from their complements
by a small monotone circuit. Recognizing sets that contain a whole
word requires superpolynomial monotone circuits. The separation
alone lets us apply their entropy inequality to an efficiently
sampled unauthorized coalition. Its view almost determines the
secret statistically, so computational privacy implies one-way
functions. For this family, sharing a uniform bit with vanishing
statistical leakage and reconstruction error requires a share of
entropy at least \(n^{(1/2-o(1))\log_2\log_2 n}\) bits.
We formalize the computational equivalence and its size and depth
refinements in Lean~4 for uniform and nonuniform security.
\end{abstract}

\section{Introduction}\label{sec:intro}

Suppose a dealer can share a bit for every access policy given by a
small monotone circuit. Authorized sets can reconstruct the bit, and
no efficient observer of an unauthorized set can tell which bit was
shared. Must one-way functions exist?

The question turns on the difference between a formula and a circuit.
On a monotone formula one can give the same bit to both children of
an OR gate and split it into two random summands modulo two at an
AND gate. With fresh randomness at each split this gives perfect
privacy with one bit per leaf \cite{BL}. A circuit can reuse one
gate in many places. Unfolding those uses can cost exponentially
many leaves. Yao showed how to handle this reuse with one-way
functions and computational privacy \cite[Theorem~9.6]{Bei}. We prove the converse.

Hajiabadi, Khazaei and Vahdani \cite[\S1.4]{HKV} asked whether
there is any class of access structures for which ordinary
computational secret sharing implies one-way functions. They proved
such an implication for a disjunction of disjoint pairs when
authorized sets must also recover the dealer's randomness. Their
proof chooses one member of each pair independently and bounds the
secret's conditional entropy on this random forbidden set
\cite[Corollary~4.9 and Theorem~4.10]{HKV}. Without randomness
recovery the same disjunction has a small perfect scheme by the
formula construction. Can one obtain the required entropy bound
for ordinary sharing of a different policy? Beimel asks whether
all polynomial-size monotone circuits have efficient information-theoretic
schemes \cite[\S10.3.3, following Question~10.5]{Bei}.

We answer both questions with one family of circuits. Its policy is
easy to evaluate, yet hiding a bit information-theoretically costs
superpolynomially many bits. The key to the computational result is
that we can \emph{sample} a forbidden set whose view reveals almost
the entire bit in every correct scheme with polynomial-length shares.
A worst-case lower bound alone would leave open how to sample such a
view.

\subsection*{Words and their complements}

B{\l}asiok, Champion, Cini, Lou and Malavolta \cite{BCCLM} proved
a superpolynomial lower bound for perfect sharing. Their policy
authorizes a set exactly when it contains a \emph{word}, a choice of one
symbol per row. Any two words intersect, so each word's complement
is forbidden.

Their entropy inequality compares the shares in a random word \(Q\)
with those in its complement \(\comp Q\). For small shares, the
complement leaves at most slightly more uncertainty about the secret
than the word, on average. This holds for every joint law of the
secret, shares and public information. We are free to choose the policy
elsewhere. We seek a monotone circuit \(C\) satisfying
\begin{equation}\label{eq:promises}
                 C(Q)=1,\qquad C(\comp Q)=0
                 \quad\text{for every word }Q .
\end{equation}
For our main parameters, deciding whether a set contains an entire
word takes \(n^{\Omega(\log\log n)}\) monotone gates. Appendix~\ref{app:closure}
proves this by restricting word containment to a multipartite clique
problem and applying Alon and Boppana's bound \cite{AB}.
The separator for \eqref{eq:promises} has nearly linear size in the
number of row--symbol pairs.

\paragraph{The circuit idea.}
A block has ordinary rows recording bits of two masks \(R,S\) and
a final row recording \(R\oplus S\). Ordinary rows can also carry
symbols from earlier blocks. Checking a whole word forces all uses
of each such symbol to agree. Instead we order the rows so that
each request for a mask bit can use an earlier wire. A short string
of bits indexes the wire, which need only work on words consistent
with that string and on their complements.

To request a bit, change a final coordinate of the row index into
a bit coordinate and reset the entire suffix. The prefix bits are
preserved and the new suffix contributes no bits. This lets many
requests share a wire. On a word, the actual masks certify acceptance.
On the complement, each wrong XOR guess forces at least one
correctly indexed request to fail.

\paragraph{From information to computation.}
The two secret bits yield efficiently samplable forbidden views at
statistical distance \(1-o(1)\). Privacy makes them computationally
indistinguishable. One-way functions follow by the criterion of
Goldreich \cite{Gol} and Naor and Rothblum \cite[Theorem~4.1]{NR}.
Appendix~\ref{app:owf} treats polynomial advice and all input lengths.

In deniable secret sharing \cite{CDKRY}, participants can fabricate
shares for a chosen message. For fixed \(n,t\), Sasaki, Yoshida and
Tanaka \cite[Theorem~5.14]{SYT} derive one-way functions from a
perfectly correct threshold scheme with computational \(t\)-privacy
and computational \emph{fake hiding} for a fixed set \(F\) of size
less than \(t\). Their entropy bound uses the fabrication algorithm.
Here small shares and reconstruction on the positive tests alone
force low conditional entropy.

\paragraph{Scope.}
Succinct computational sharing \cite{ABIKLV,LNW} seeks short
shares relative to a representation of the policy. Our hypothesis
allows a different scheme and an arbitrary polynomial bound for
each family. On the information-theoretic side, exponential
separations of monotone circuits from monotone span programs
give lower bounds for linear sharing \cite{RPRC}, including over
arbitrary fields \cite{PR}. Our entropy bound
covers nonlinear schemes, unrestricted computation, a public
message, and errors in both correctness and privacy.

\paragraph{Formal verification.}
The Lean~4 proof of Theorem~\ref{thm:main} has entry point
\texttt{SSOWF.R1} in the accompanying repository at \leanrepo.
Section~\ref{sec:formal} explains how the formal construction and
the quantitative construction below differ.

\section{Model and results}\label{sec:model}

Write \([n]=\{1,\ldots,n\}\). We identify coalitions with their
indicator vectors. An access family \(G=(G_n)\) consists of monotone
predicates on \(\bits^n\). A coalition \(A\) is authorized if
\(G_n(A)=1\) and forbidden otherwise. We write \(\mP\) for the
families generated by a deterministic polynomial-time algorithm
which, on \(1^n\), outputs a monotone Boolean circuit with an explicit
list of gates and wires. Fan-out is unrestricted. Unless specified
otherwise, gates are binary AND and OR gates. Constants are allowed.
Write \(\monP\) for polynomial-time predicates monotone on the whole
Boolean cube. Evaluation gives \(\mP\subseteq\monP\).

\paragraph{Computational sharing.}
A scheme for \(G\) has two uniform probabilistic polynomial-time
algorithms. Given \(1^\lambda,1^n\) and a bit \(b\), the dealer produces
\[
             (J,X_1,\ldots,X_n)\gets
                 \Share(1^\lambda,1^n,b).
\]
Here \(J\) is public and each \(X_i\) is a private string. Lengths
may vary. The two parameters are public.
The following conditions hold for every polynomially bounded choice
\(n=n(\lambda)\ge 1\), including choices that need not be computable.
Negligibility is in \(\lambda\).

\begin{itemize}
\item \emph{Correctness.} The error probability of
\(\Rec(1^\lambda,1^n,A,J,X_A)\) is negligible, uniformly over the
two bits and all authorized \(A\). We write \(X_A=(X_i)_{i\in A}\)
in increasing order.
\item \emph{Static privacy.} A uniform probabilistic polynomial-time
sampler chooses a forbidden \(A\) before the dealer runs and keeps its
random tape \(T\). Its coins are independent of the dealer's.
For each sampler and uniform probabilistic polynomial-time test,
the difference in acceptance probabilities on \((T,A,J,X_A)\)
for \(b=0,1\) is negligible. The sampler must choose a forbidden set
on every tape for all sufficiently large \(\lambda\) along the
chosen sequence.
\end{itemize}
Keeping the tape permits any efficiently computed state, including
\(A\) itself. Public information can be copied into every share when
the empty coalition is forbidden. We write \(\CSS(G)\) for existence
of such a scheme and \(\CSS(\mathcal C)\) for its existence for every
family in \(\mathcal C\). The algorithms and all polynomial bounds
may depend on the family.

\paragraph{One-wayness.}
We write \(\OWF\) for the existence of a deterministic polynomial-time,
length-preserving function \(f\colon\bits^*\to\bits^*\) such that for
every uniform probabilistic polynomial-time inverter \(I\),
\[
        \Pr\big[f(I(1^m,f(U_m)))=f(U_m)\big]
\]
is negligible in \(m\). Here \(U_m\) is uniform on \(\bits^m\).
Any preimage counts, and the requirement applies across all lengths.

\paragraph{Nonuniform security.}
In the advice version, distinguishers and inverters may receive
arbitrary polynomial-length advice indexed by the security parameter
or input length, respectively. For sharing we allow arbitrary fixed
sequences of forbidden sets. Equivalently, before the independent
dealer coins are drawn the adversary may choose a random forbidden
set and retain polynomial-length state. Indeed, if a randomized
choice gives distinguishing advantage \(\eta\), some fixed choice
of the set and state gives advantage at least \(\eta\). The state
can be included in the advice. In both models the dealer,
reconstruction algorithm and evaluation of \(f\) stay uniform.
Hajiabadi et al.\ \cite[Remark~2.2 and Definition~2.11]{HKV}
use fixed sequences and nonuniform tests. Our necessity argument
uses only \(n=\lambda\).

\begin{theorem}[Computational secret sharing]\label{thm:main}
For uniform security, and also with nonuniform security on both sides,
\[
       \CSS(\mP)\ \Longleftrightarrow\ \OWF,
       \qquad
       \CSS(\monP)\ \Longrightarrow\ \OWF .
\]
For every \(g\colon\mathbb N\to\mathbb N\) tending to infinity and computable in polynomial
time from \(1^n\), with binary output, there is a single
\(G\in\mP\) such that
\[
                        \CSS(G)\ \Longleftrightarrow\ \OWF
\]
in both models. Every input is relevant. The family has P-uniform
circuits with \(n+o(n)\) binary gates and depth \(O(g(n)\log n)\),
and P-uniform unbounded fan-in circuits of linear size and depth
\(O(g(n))\).
\end{theorem}

The size is asymptotically optimal. In the part of a circuit feeding
the output, \(s\) binary gates and \(n\) relevant inputs give a
connected graph with at least \(n+s-1\) edges and at most \(2s\).
Thus \(s\ge n-1\). The depth bounds approach a second natural
threshold. A logarithmic-depth binary circuit unfolds into a
polynomial-size formula. The same holds for a bounded-depth,
polynomial-size circuit of unbounded fan-in. The formula scheme
then gives polynomial-size perfect sharing unconditionally.

\paragraph{Information-theoretic cost.}
All logarithms and entropies are in base two, except for the natural
logarithm \(\ln\). Let \(\binent\) denote binary entropy and
\(\TV\) total variation distance. For a shared uniform bit \(B\),
let \(\eps\le 1/2\) bound reconstruction error on each authorized
coalition and let \(\nu\) bound the distance between the two laws of
\((J,X_A)\) given \(B=0,1\) on each forbidden coalition. The next
result uses no computational restrictions.

\begin{theorem}[Statistical cost]\label{thm:stat}
There is an explicit family \(G\) witnessing the equivalence in
Theorem~\ref{thm:main}, with \(n+o(n)\) binary gates, every input
relevant and depth \(n^{o(1)}\), for which the following holds.
If \(1-\nu-\binent(\eps)\) is bounded below by a positive constant,
then
\[
 \max_{i\in[n]} H(X_i)
       \ \ge\ n^{\,\frac12\log\log n-\log\log\log n-O(1)} .
\]
For perfect sharing of a discrete secret \(S\) with
\(0<H(S)<\infty\), the same lower bound holds for
\(\max_i H(X_i)/H(S)\). Public information is unrestricted.
For every \(g\) in Theorem~\ref{thm:main} one can choose a family
obeying its depth bounds with superpolynomial cost in both settings.
\end{theorem}

\noindent
The principal exponent in Theorem~\ref{thm:stat} is that of
\cite{BCCLM}. The added restriction is the circuit complexity of
the access policy. Both the statistical lower bound and the
cryptographic implication will follow from one estimate for a pair
of sampled views.

\section{The two observations}\label{sec:words}

We give the word distribution from \cite{BCCLM} in binary coordinates.
The labeling and the reduction from a separator to a sampled
forbidden view build on preliminary work of the first author.
A word is a set with one element in each row of a rectangular array.
Each array position is a possible participant. Taking a complement
means keeping all the other positions in \emph{every} row.

\subsection{The recursive distribution}

Fix integers \(a\ge1\) and \(k\ge0\). At level \(j\) put
\[
 \ell_j=2a+2j,\quad M_j=2^{\ell_j},\quad
 w_0=4a+1,\quad w_{j+1}=w_j^2(2\ell_{j+1}+1),\quad
 N_j=w_j M_j .
\]
There are \(w_j\) rows and the alphabet of each row is
\(\{0,\ldots,M_j-1\}\). We use the same notation for a symbol and
its \(\ell_j\)-bit expansion, starting at the low bit. A local
block of length parameter \(\ell\) has coordinates in the order
\[
            R_0,\ldots,R_{\ell-1},\
            S_0,\ldots,S_{\ell-1},\ * .
\]
The first \(2\ell\) coordinates are called ordinary. The last is
called final. The block has two independent uniform \(\ell\)-bit
masks \(R,S\). A coordinate name such as \(R_d\) also denotes
the bit at that coordinate.

At level zero the block has parameter \(\ell_0\). Its ordinary
symbols are the individual bits, viewed as the integers zero and
one. Its final symbol is \(R\oplus S\), with bitwise XOR.
At level \(j+1\), draw a level-\(j\) outer word \(U\), and for
each outer row \(i\) draw a level-\(j\) inner word \(V_i\).
For each pair of rows \((i,h)\) take a fresh block with parameter
\(\ell_{j+1}\). All word and block samples in this step are
independent. The symbols in block \((i,h)\) are
\begin{equation}\label{eq:block}
\begin{array}{c|ccc}
 z & R_d & S_d & * \\ \hline
 L_{(i,h,z)} & 4U_i+2R_d & 4(V_i)_h+2S_d & R\oplus S .
\end{array}
\end{equation}
Here \(U_i\) and \((V_i)_h\) denote symbols. A seed \(\sigma\)
lists the mask bits in a fixed order and specifies the word
\(Q(\sigma)=\{(t,L_t(\sigma)):t\text{ a level-}k\text{ row}\}\).
It uses exactly \(w_k-1\) bits. Indeed, the base case uses \(4a\)
bits, and the step uses
\((1+w_j)(w_j-1)+2\ell_{j+1}w_j^2=w_{j+1}-1\).

Two words always meet. In a base block, disagreement at every
ordinary coordinate complements both masks, leaving their XOR
unchanged. At the next level, choose a row \(i\) where the two outer
words agree, then a row \(h\) where the two corresponding inner words
agree. The same block argument applies at \((i,h)\).

\subsection{The entropy inequality}

Write \(Y=(Y_i)_{i\in\mathcal U}\) for observations indexed by the
\(N_k\) positions \(\mathcal U\), and \(Y_{-i}\) for the tuple
omitting \(i\). Define
\begin{equation}\label{eq:alpha}
               \alpha=\frac{w_k^3}{2^a},
               \qquad D=2^{a(k+1)} .
\end{equation}

\begin{lemma}[B{\l}asiok et al.\ {\cite{BCCLM}}]\label{lem:source}
Let \(Z,J,Y\) have any finite joint law. Independently choose a
uniform seed \(\sigma\) and write \(Q=Q(\sigma)\). If
\(d\ge\max_i I(Y_i;Y_{-i}\mid J)\), then
\begin{equation}\label{eq:gap}
 H(Z\mid \sigma,J,Y_{\comp Q})-H(Z\mid \sigma,J,Y_Q)
          \ \le\ \alpha\left(H(Z\mid J)+\frac dD\right).
\end{equation}
In particular, one may take \(d=\max_i H(Y_i)\).
\end{lemma}

\paragraph{Identifying the cited statement.}
We use the finite-law lemma
\sourceurl{Theorem}{\texttt{Secrets.lemma\_three}} in the proof
accompanying \cite{BCCLM}. Its statement unfolds through
\sourceurl{Reduction}{\texttt{FiniteGap}},
\sourceurl{Sampling}{\texttt{GapBound}} and
\sourceurl{Information}{\texttt{gap}}.
Observations are partitions of the positive-probability atoms.
Joining partitions corresponds to observing tuples. Conditioning
on the independent seed writes each entropy on the left as the
corresponding seed average. The common change of logarithm base
cancels.

For clarity, the binary coordinates in \eqref{eq:block} are
row-wise permutations of the source
\sourceurl{Construction}{alphabets}. On an ordinary base row,
send the two constant bit strings to the integers zero and one
and extend to a permutation. At a recursive ordinary row
the old symbol \(v\) and two bits \(b,c\) are sent to
\(4\pi(v)+2b+c\), using the child row's permutation \(\pi\).
The last bit \(c\) equals zero on actual words. On a final row
invert the source's alphabet bijection and read the resulting
XOR as an integer. These bijections transport words, complements
and all the information budgets together.

\paragraph{Countable alphabets.}
The version with \(d=\max_i H(Y_i)\) also holds for discrete
variables when \(H(Z)<\infty\). If \(d\) is finite, first truncate
\(Z\) to a finite alphabet. Replace \(J\) and each \(Y_i\) by
successively finer finite partitions isolating their first \(m\)
values and pooling the rest. These replacements never increase
the share entropy bound. For a finite target the conditional
probabilities converge almost surely and the entropies converge
by bounded convergence. Finally remove the truncation of \(Z\).
For any conditioning variable the resulting error is at most the
entropy of \(Z\) given its truncation, which tends to zero.
The case \(d=\infty\) is immediate.

\begin{corollary}[Two sampled views]\label{cor:views}
In Lemma~\ref{lem:source} take \(Z\) to be a uniform bit \(B\),
and keep the same budget \(d\). Put
\[
          V^+=(\sigma,J,Y_Q),\qquad
          V^-=(\sigma,J,Y_{\comp Q}).
\]
If the mean error of some decoder on \(V^+\) is at most
\(\eps\le1/2\), then
\begin{align}
 H(B\mid V^-)&\le\binent(\eps)+\alpha(1+d/D),\label{eq:viewentropy}\\
 \TV\bigl(\mathcal L(V^-\mid B=0),\mathcal L(V^-\mid B=1)\bigr)
   &\ge 1-\binent(\eps)-\alpha(1+d/D).\label{eq:tv}
\end{align}
\end{corollary}

\begin{proof}
Given the positive view and the decoder's independent coins,
one error bit suffices to recover \(B\). Its entropy is at most
\(\binent(\eps)\). The coins do not change \(H(B\mid V^+)\), so
Lemma~\ref{lem:source} gives \eqref{eq:viewentropy}. For
\(p=\Pr[B=1\mid V^-]\), the distance in \eqref{eq:tv} equals
\(\E|2p-1|\) by Bayes' rule. As in \cite[Lemma~5.12]{SYT},
concavity on each side of \(1/2\) gives
\(\binent(p)\ge 1-|2p-1|\). Taking expectations and applying
\eqref{eq:viewentropy} proves \eqref{eq:tv}.
\end{proof}

The role of the circuit is now precise. We need a policy for which
the first view always permits reconstruction and the second is
always subject to privacy. We construct it before choosing the
asymptotic parameters.

\section{A small monotone separator}\label{sec:circuit}

\begin{theorem}[Separation of words and complements]\label{thm:sep}
Let \(m=2^{k+1}-1\). A monotone circuit on the \(N_k\) positions
satisfying \eqref{eq:promises} can be constructed with at most
\(6N_k2^m\) binary gates and depth at most
\((2^m-1)(2\ell_k+2)\). With unbounded fan-in, the same predicate
has depth at most \(4(2^m-1)\) and \(O(N_k2^m\ell_k)\) wires.
Both descriptions can be generated in time polynomial in \(N_k\).
\end{theorem}

The natural recursive test for containing a word passes whole
symbols down the recursion. A symbol has \(2a+2j\) bits at level
\(j\). We will attach at most \emph{one bit per coordinate} of a
row description to each wire. An XOR of two long masks can still
appear in the symbol computed at that row. The key point is that
each bit of the masks can be checked at an earlier wire with just
such a short index.

\subsection{Rows and their prefixes}

Write a row \(t\) as a list of local coordinates. At a leaf the
list consists of the one coordinate. At a recursive row \((i,h,z)\)
concatenate the list for \(i\), the list for \(h\), and \(z\), in
that order. Thus the list has \(m\) positions, one per node of a
complete binary tree in postorder. For each position its level
specifies the mask length and the coordinate alphabet. Every
choice of one coordinate per position is a row. Order the rows
lexicographically, with the final coordinate \(*\) last in each
alphabet.

Fix a seed. At position \(s\), the pair of masks in use is determined
by the strict prefix \(t_1,\ldots,t_{s-1}\). To see this, the outer
subtree uses an independent word with the same property by induction.
The inner subtree's seed is selected by the complete outer row,
which precedes it. The parent's masks are indexed by the two
completed child rows. In particular, changing coordinate \(s\)
itself leaves its masks unchanged.

The \emph{tag} \(F_t(\sigma)\) is the list of bits read at every
ordinary coordinate of \(t\), in order, skipping every \(*\).
Its length \(b_t\le m\) depends only on \(t\). We include the
ordinary coordinates of \emph{both} subtrees, even when only one
child contributes to the row symbol. This gives a simple rule for
passing to a prefix.

\begin{lemma}[Predecessor rows]\label{lem:row}
For every row \(t\), its symbol has one of the forms
\[
           \phi_t(F_t)
           \qquad\text{or}\qquad
           \phi_t(F_t,R\oplus S),
\]
where, in the second form, \(R,S\) are the masks at a position
\(s\) determined by \(t\) with \(t_s=*\).
For each \(D'\in\{R,S\}\) and each bit \(d\) of that mask, an
earlier row \(p(t,D',d)\) satisfies, for every seed,
\begin{equation}\label{eq:predecessor}
       F_{p(t,D',d)}=(F_t)_{<s}\concat D'_d .
\end{equation}
Here \((F_t)_{<s}\) contains just the bits from positions before \(s\).
\end{lemma}

\begin{proof}
Follow the symbol from the root. At a recursive ordinary coordinate
\eqref{eq:block} selects one child and appends the chosen bit and
a zero to its symbol. At an ordinary leaf the symbol is a bit.
At a final coordinate at any level the symbol is one XOR, and the
descent stops. Unwinding the path gives the stated function
\(\phi_t\).

When the descent stops at a final coordinate \(s\), copy all
coordinates before \(s\), put the ordinary coordinate \(D'_d\)
at \(s\), and replace everything after \(s\) by \(*\).
The new row is earlier because the first change replaces a final
coordinate by an ordinary one. Prefix dependence preserves all
earlier bits and the mask at \(s\). The new suffix contributes
no bits. This proves \eqref{eq:predecessor}.
\end{proof}

\paragraph{Example.}
At level one consider \(t=(R_i,*,S_d)\). Let \(c\) be the outer
bit, \(r,s\) the two masks of the inner word chosen by the first
coordinate, and \(b\) the bit read at the parent. The symbol is
\(4(r\oplus s)+2b\). The two predecessors for bit \(j\) of the
XOR are read directly from the row.
\[
 \begin{array}{c@{\qquad}c@{\qquad}c}
      & \text{row} & \text{tag}\\ \hline
   \text{current} & (R_i,*,S_d) & (c,b)\\
   \text{first mask} & (R_i,R_j,*) & (c,r_j)\\
   \text{second mask} & (R_i,S_j,*) & (c,s_j)
 \end{array}
\]
Changing the middle coordinate can change both parent masks.
Resetting the last coordinate removes any need to know their bits.

\subsection{The wire invariant}

Write \(x_{t,z}\) for the input indicating membership of position
\((t,z)\). For each row \(t\) and each tag value
\(\tau\in\bits^{b_t}\) construct a wire \(H_{t,\tau}\), in increasing
row order. Its required behavior is
\begin{equation}\label{eq:wire}
 F_t(\sigma)=\tau\quad\Longrightarrow\quad
 H_{t,\tau}(Q(\sigma))=1
 \quad\text{and}\quad
 H_{t,\tau}(\comp{Q(\sigma)})=0 .
\end{equation}
The circuit never has to compute the tag from the input.
The tag labels a wire in the circuit description. No condition
is imposed at this wire for seeds with a different tag.

In the first case of Lemma~\ref{lem:row}, use
\(H_{t,\tau}=x_{t,\phi_t(\tau)}\).
In the second case, let \(\ell\) be the mask length at the stopping
position \(s\), and let \(\gamma\) be the part of \(\tau\) from
positions before \(s\). For \(0\le d<\ell\) and \(e,b\in\bits\), put
\begin{align}
 U_{d,e} &= H_{p(t,R,d),\,\gamma\concat e},
 & W_{d,e} &= H_{p(t,S,d),\,\gamma\concat e},\notag\\
 P_{d,b} &=\bigvee_{e\in\bits}
              (U_{d,e}\wedge W_{d,e\oplus b}).\label{eq:bitcheck}
\end{align}
The new wire is
\begin{equation}\label{eq:gates}
 H_{t,\tau}=
 \bigvee_{z\in\bits^\ell}
 \left(x_{t,\phi_t(\tau,z)}
      \wedge\bigwedge_{0\le d<\ell} P_{d,z_d}\right).
\end{equation}
All XORs in these formulas occur in fixed indices. The only gates
acting on the coalition are AND and OR.

\begin{proof}[Proof of the invariant]
Fix \(\sigma\) with the required tag. In the first case the
indicated input is present in the word and absent in its complement.
In the second case, consider first the word itself. Use
\(z=R\oplus S\) in \eqref{eq:gates}. At bit \(d\) choose \(e=R_d\).
Both predecessor tags in \eqref{eq:bitcheck} are correct by
\eqref{eq:predecessor}. Induction makes both wires true, and the
terminal input is present.

On the complement the terminal input for the actual XOR is absent.
For any other \(z\), choose \(d\) with \(z_d\ne R_d\oplus S_d\).
For each choice of \(e\) we have
\[
                e=R_d\qquad\text{or}\qquad e\oplus z_d=S_d .
\]
Indeed, disagreeing in both bits would preserve their XOR.
Consequently every conjunction in \(P_{d,z_d}\) has at least one
predecessor with its correct tag. That predecessor is false by
induction. Thus every possible \(z\) is ruled out.
\end{proof}

\subsection{Cost and uniformity}

\begin{proof}[Proof of Theorem~\ref{thm:sep}]
The last row has all coordinates final. Its tag is empty for every
seed, so \eqref{eq:wire} gives \eqref{eq:promises} at a single output.

At a fixed wire the bit checks use \(6\ell\) binary gates.
To implement \eqref{eq:gates}, start with the \(2^\ell\) terminal
inputs indexed by \(z\). Eliminate one bit \(d\) at a time. For
each fixed assignment of the remaining bits, replace the pair
\(v_0,v_1\) by
\[
                (P_{d,0}\wedge v_0)\vee(P_{d,1}\wedge v_1).
\]
Distributivity gives \eqref{eq:gates} after the last elimination.
The additional cost is \(3(2^\ell-1)\) gates. Since \(2\ell\le2^\ell\),
the total is at most \(6M_k\) per wire index \((t,\tau)\), of which
there are at most \(w_k2^m\).

Read the indicators \(\mathbf 1_{\{t_s=*\}}\), in list order, as a
binary integer with the most significant bit first. Each predecessor
strictly decreases this integer, even when a long suffix is reset.
At rank zero only input wires are needed. A dependency adds at most
\(2\ell_k+2\) binary levels, giving the stated depth. With unbounded
fan-in use \eqref{eq:bitcheck} and \eqref{eq:gates} directly, for four
levels and \(O(\ell_k M_k)\) wires per index.

Finally \(w_k\) is a product of \(m\) coordinate alphabet sizes,
each at least two, so \(2^m\le w_k\). Enumerating rows, tags,
terminal symbols and the indicated predecessors, while recording
wire numbers for earlier rows, takes polynomial time in \(N_k\).
The resulting circuit is monotone on the entire cube.
\end{proof}

\section{One family at every length}\label{sec:lengths}

We first make the separator smaller than the available budget of
\(n\) gates. We then use the spare gates to make all \(n\) inputs
relevant. The recursion depth must tend to infinity \emph{before}
a sharing scheme is chosen, since the degree of its polynomial
bound is unknown.

\subsection{Choosing the parameters}

For sufficiently large \(n\) let
\begin{equation}\label{eq:parameters}
 L=\lfloor\log n\rfloor,\qquad t=1+\lfloor\log L\rfloor,\qquad
 a=\lfloor L/2\rfloor-\lceil 2L/t\rceil,\qquad
 k_0=\left\lfloor\log(L/t^2)\right\rfloor .
\end{equation}
The quantitative family uses \(k=k_0\). For a prescribed \(g\) in
Theorem~\ref{thm:main}, take the largest \(0\le k\le k_0\) satisfying
\begin{equation}\label{eq:cap}
                         2^{2^{k+1}-1}\le g(n).
\end{equation}
In both cases \(k\to\infty\), since each fixed \(k\) is eventually
permitted. All comparisons can be made with integers by comparing
powers of two. At lengths where the choices are undefined, \(a<1\),
or \(N_k>n\), use the conjunction of all inputs. We verify that
only finitely many lengths are exceptional.

With \(m=2^{k+1}-1\le 2L/t^2\), the product description of the rows
gives
\begin{align*}
 \log w_k &\le m\log(2\ell_k+1)\le (2+o(1))L/t,\\
 \log M_k &=2a+2k\le L-4L/t+2t .
\end{align*}
It follows that
\begin{equation}\label{eq:slack}
     N_k2^m\ell_k=o(n),\qquad
     \alpha=n^{-1/2+O(1/t)},\qquad D=n^{\omega(1)} .
\end{equation}
Indeed, the logarithm of the first expression is at most
\(L-(2-o(1))L/t\), and \(\log_n D=(k+1)a/\log n\).
For the uncapped choice,
\begin{equation}\label{eq:exponent}
 \log_n D=\tfrac12\log\log n-\log\log\log n+O(1)
\end{equation}
because \(k_0=\log L-2\log t+O(1)\) and
\(a/\log n=1/2-O(1/t)\). Thus even at the full depth the separator
uses \(o(n)\) binary gates. Its depth is \(n^{o(1)}\), or
\(O(g(n)\log n)\) under \eqref{eq:cap}.

\subsection{Making every participant essential}

A position is \emph{active} if it occurs in some word. We use a
property of the words that is stronger than pairwise intersection.

\begin{lemma}\label{lem:partner}
For any word \(Q\) and any position \(i\in Q\) there is a word
\(Q'\) such that \(Q\cap Q'=\{i\}\). Consequently every word is
a minimal accepting input of every monotone separator satisfying
\eqref{eq:promises}.
\end{lemma}

\begin{proof}
At level zero, to keep just the final symbol, complement both
masks. To keep one ordinary bit, complement all bits of the two
masks except that bit. This changes the final XOR.

At a recursive row \((u,h,z)\), use induction to choose a partner
for the outer word meeting it only at \(u\). Choose a partner for
the inner word there meeting it only at \(h\). Choose the remaining
inner words arbitrarily. In block \((u,h)\) use the base rule for
\(z\). In any other block at least one of the two child symbols
differs. If the outer symbols differ, leave the first mask unchanged
and complement the second. Otherwise complement the first and leave
the second unchanged. In either case both kinds of ordinary symbols
differ, and the final XOR changes.

Now \(Q\setminus\{i\}\subseteq\comp{(Q')}\). Monotonicity and
\eqref{eq:promises} force rejection after deleting \(i\).
\end{proof}

Let \(v\) be the number of active positions. The active symbols
are easy to list. At an ordinary base row both bits occur, at a
recursive ordinary row each possible child symbol occurs with
either fresh bit, and at a final row every symbol occurs. Set the
other inputs of the separator to zero. Words are unchanged and the
complement restricted to active positions is still rejected by
monotonicity.

Partition the \(n\) participants into \(v\) nonempty groups \(T_i\),
indexed by the active positions, with sizes differing by at most
one. Replace input \(i\) by the conjunction of all participants
in \(T_i\). This defines \(G_n\). For any word let
\[
              A^+(Q)=\bigcup_{i\in Q} T_i,\qquad
              A^-(Q)=[n]\setminus A^+(Q) .
\]
The first set is authorized and the second forbidden. Removing
one participant from \(A^+(Q)\) turns off exactly one selected
position, so Lemma~\ref{lem:partner} makes \(A^+(Q)\) minimal.
Every participant belongs to some such set.

Balanced conjunctions add \(n-v\) binary gates and at most
\(\lceil\log n\rceil\) levels. Since \(v\le N_k=o(n)\), the total
is \(n+o(n)\) gates. In the unbounded fan-in description the groups
add one level and at most \(n\) wires, while the core uses \(o(n)\)
wires by \eqref{eq:slack}. The construction and both samplers are
uniform.

\subsection{Lower bounds and a single forbidden sampler}

Set \(b_n=\lceil n/v\rceil\) and \(d_n=\max_{j\in[n]} H(X_j)\).
For an active position use \(Y_i=X_{T_i}\) in
Lemma~\ref{lem:source} and put a constant at every other position.
This gives \(d\le b_n d_n\) by subadditivity. Conditioned on
\(\sigma\), the observations of the two tests are exactly the shares
of \(A^+(Q)\) and \(A^-(Q)\), up to a fixed reordering.

\begin{proof}[Proof of Theorem~\ref{thm:stat}]
Since the seed is independent of the bit and is retained in the
view, the distance for the negative test equals the average of
the distances for its fixed coalitions. It is at most \(\nu\).
By \eqref{eq:tv},
\begin{equation}\label{eq:statlower}
             d_n\ge
        \frac{D}{\alpha b_n}
              \bigl(1-\nu-\binent(\eps)-\alpha\bigr).
\end{equation}
For a perfect scheme on a general secret \(S\), the left side of
\eqref{eq:gap} is \(H(S)\). The same argument gives
\[
                 \frac{d_n}{H(S)}
                  \ge \frac{D(1-\alpha)}{\alpha b_n}.
\]
Even \(b_n\le n\) suffices. Apply \eqref{eq:slack} and, for
\(k=k_0\), \eqref{eq:exponent}. The choice \(g(n)=n\) leaves
\(k_0\) uncapped for all sufficiently large lengths.
\end{proof}

\begin{proposition}[A fixed sampler suffices]\label{prop:sampler}
Use either parameter choice and set \(\lambda=n\).
Suppose a uniform polynomial-time dealer shares a bit. Assume that
some decoder, possibly unbounded, recovers a uniform bit on
\(A^+(Q)\) with mean error \(o(1)\). Then the two efficiently
samplable laws of
\[
              V^-=(\sigma,J,X_{A^-(Q)})
\]
for the two fixed secrets have statistical distance \(1-o(1)\).
If these laws are computationally indistinguishable, one-way
functions exist. The implication also holds with polynomial advice.
\end{proposition}

\begin{proof}
A private string of length at most \(p(n)\) has entropy at most
\(p(n)+1\), by counting all possible lengths. For the polynomial
of this particular dealer we have \(b_n d_n/D=o(1)\).
Equation~\eqref{eq:viewentropy} gives \(H(B\mid V^-)=o(1)\),
and \eqref{eq:tv} gives the distance claim. The two laws can be
sampled by first drawing \(\sigma\) and then running the dealer on
the chosen bit with fresh coins. The final implication is the
classical distribution-pair criterion \cite{Gol,NR}. For both
security models we prove the needed form in
Lemma~\ref{lem:owf} of Appendix~\ref{app:owf}.
\end{proof}

\section{The computational equivalence}\label{sec:equiv}

\paragraph{Necessity.}
Apply a scheme for the family of Section~\ref{sec:lengths} to
\(n=\lambda\). Correctness gives the reconstruction hypothesis of
Proposition~\ref{prop:sampler}. The adversary samples \(A^-(Q)\)
before dealing and keeps \(\sigma\). This is one uniform legal
sampler, determined entirely by the family. The view in the
proposition is a projection of its view in the privacy experiment,
so the two laws are computationally indistinguishable. On exceptional
lengths use the empty forbidden set. In the advice model a fixed
sequence of forbidden coalitions suffices by the averaging argument
of Section~\ref{sec:model}. Proposition~\ref{prop:sampler} yields
\(\OWF\) in the respective model. The two class implications follow
because the constructed family belongs to \(\mP\subseteq\monP\).

\paragraph{Sufficiency.}
We give a version of Yao's construction using a public table
\cite[Theorem~9.6 and Remark~9.7]{Bei}. The reduction must be
uniform even for a noncomputable sequence \(n(\lambda)\). By the pseudorandom
generator theorem of H{\aa}stad, Impagliazzo, Levin and Luby
\cite[Theorem~6.3]{HILL} and polynomial iteration, one-way functions
give pseudorandom generators of any prescribed polynomial stretch.
We use the \href{https://github.com/cslib-community/cslib-frontier/blob/061333a4d0af8cc65a1521ac3e6fb79d9cd52e3b/CslibFrontier/Crypto/Computational/OneWayToPRG.lean#L58-L73}{uniform and advice versions} in \cite{CSLib}, each starting with
one bit of stretch at every seed length.

Fix a P-uniform monotone circuit family. Let
\(m=(\lambda+n)^2+n\) be the key length. Both parameters can be
recovered from \(m\) by taking the integer square root and the
remainder. Also \(m\ge\lambda,n\), and \(m\) is polynomial in
\(\lambda\) on every allowed sequence. Thus a reduction given a
challenge at length \(m\) can generate the correct circuit and run
the adversary on the two correct parameters.

\subsection{A public table of rules}

List the nodes in topological order. An AND gate \(v\) gives one
rule with both children as premises and target \(v\). An OR gate
gives two rules, one per child. A true constant has an empty-premise
rule and a false constant has none. Add a terminal node with a
one-premise rule from the circuit output. Starting with the input
nodes in \(A\), closing under the rules gives exactly the nodes
that evaluate to true on \(A\).

Give each nonterminal node \(v\) an independent uniform \(m\)-bit
key \(K_v\). The terminal key is the secret bit padded with zeros
to length \(m\). Participant \(i\) receives the key at input \(i\).
Expand each nonterminal key by the generator into \(m\)-bit blocks,
one per occurrence of its node as a premise. A fixed polynomial in
\(m\) bounds their number for the chosen family. Use that many
blocks and discard the surplus. For a rule \(r\) with target \(v\),
publish
\begin{equation}\label{eq:rule}
          C_r=K_v\ \oplus
             \bigoplus_{u\text{ a premise of }r} P_{u,r},
\end{equation}
where each occurrence uses a separate block \(P_{u,r}\).
Knowing all premise keys reveals \(K_v\). Evaluating the true
nodes in order recovers the secret exactly for every authorized set.

\subsection{The privacy hybrid}

Fix the bit and sample the coalition before the dealer. Call a node
false if it evaluates to zero on this coalition. In topological
order, replace the entire expansion of each false nonterminal node
by fresh uniform blocks. Leave true nodes unchanged.

Consider the transition at a false node \(v\). Its key is absent
from the observed input shares. Every rule targeting \(v\) has
at least one earlier false premise. The corresponding uniform block
has already been substituted and occurs only in that rule. We can
therefore sample all ciphertexts targeting \(v\) as independent
uniform strings. This includes the case of no incoming rule.
The only remaining use of \(K_v\) is its expansion in the outgoing
rules. A single generator challenge supplies exactly those blocks
without giving the reduction \(K_v\).

Make one transition per nonterminal node, including an identity
transition at each true node. Pad with identity transitions to the
next power of two. The padded length \(L\) depends only on
\((\lambda,n)\), independently of the sampled coalition.
Choose a uniform transition and use the simulation above, ignoring
the challenge for an identity transition. On invalid encodings
or if the sampler fails to return a forbidden set, output a fixed
bit. For a legal sampler, if \(p_i\) denotes the test's acceptance
probability after \(i\) transitions, the signed gap is exactly
\[
              \frac1L\sum_{i=1}^L (p_{i-1}-p_i)
                    =\frac{p_0-p_L}{L}.
\]
An inverse-polynomial gap along any allowed sequence would give
one at infinitely many key lengths. The reduction uses no advice
about that sequence. With polynomial advice, the state and advice
at the decoded parameters can instead be supplied at the
corresponding key length.

In the last hybrid the terminal is false. Its ciphertext is
independently uniform for the same reason as in the transition
argument. No other value depends on the secret. Both fixed-bit
experiments are therefore indistinguishable from the same
distribution. This proves privacy
and completes the proof of Theorem~\ref{thm:main}.
\hfill\(\square\)

\section{Formal verification and scope}\label{sec:formal}

The declaration \texttt{SSOWF.R1} in \texttt{SSOWF/Theorem.lean}
proves Theorem~\ref{thm:main}. The project uses Lean~4.37.1, the
finite entropy theorem in \cite{BCCLM}, and the machine model,
cryptographic games, amplification and pseudorandom generator
theorems of CSLib Frontier \cite{CSLib}. The formalization treats
the security parameter and the number of participants as separate
unary inputs. Necessity restricts to the diagonal. For sufficiency
the formal proof uses the pairing function \texttt{Nat.pair}
and publishes the extra shares of a padded circuit.

The formal proof takes a second route to the size bound. For
\(n\ge4\) it enumerates mask pairs in a circuit \(C\) on
\(s=2^{\lfloor(\log n)/6\rfloor}\) inputs. Its gate budget is at most
\(2s^5=o(n)\). With a selector \(u\) and a second participant \(v\)
outside \(C\), the output is
\[
               (x_u\wedge C)\ \vee\ \bigwedge_{i\ne u} x_i .
\]
Both tests include \(u\) and omit \(v\). The selector share joins
the public observation in the entropy inequality. With \(x_u=0\)
all other inputs are pivotal at the all-ones assignment on those
inputs. With \(x_v=0\) and \(C=1\) the selector is pivotal.
The formal construction preserves the asymptotic gate and depth
bounds in Theorem~\ref{thm:main}. The short-tag gate count,
the quantitative statistical estimate of Theorem~\ref{thm:stat}
and the clique restriction in Appendix~\ref{app:closure} are
proved here on paper.

\paragraph{A remaining question.}
Can the same two families of sets be separated by a polynomial-size
directed graph whose edges are enabled by the participants, with
acceptance by source-to-sink reachability? Such a separator would
bring the information bound to the directed connectivity problem
of \cite[\S10.3.4]{Bei}. The present circuit shares a predecessor
between many conjunctions. A path that enters a shared subgraph
would also have to leave it at a destination consistent with the
conjunction that requested it.

\appendix
\section{From a sampled view to one-way functions}\label{app:owf}

We spell out the special case of the distribution-pair criterion
used in Proposition~\ref{prop:sampler}. The reduction follows the
distributional approach of Impagliazzo and Luby \cite{IL}.
We use linear hashing to control which preimages a successful
inverter can return. The same proof handles advice.

\begin{lemma}\label{lem:owf}
Let \(B\) be uniform on \(\bits\), and let \(Y\) be generated by
a uniform polynomial-time sampler on \(1^n,B\) with independent
coins. Suppose \(H(B\mid Y)=o(1)\) but every efficient predictor
given \(1^n,Y\) has success at most \(1/2+\operatorname{negl}(n)\).
Then a length-preserving one-way function exists. The statement
also holds with polynomial advice on both sides.
\end{lemma}

In the application, a predictor with success \(1/2+\eta\)
distinguishes the two conditional laws with advantage \(2\eta\)
by outputting its guess. The entropy assumption is
\eqref{eq:viewentropy}.

\begin{proof}
We first build a family of functions on which every efficient
inverter incurs inverse-polynomial failure. We then amplify
failure and remove the length parameter.

\paragraph{The preimage problem.}
Write \(Y=f_n(X)\) where \(X\) is uniform on \(\bits^b\),
the first bit of \(X\) is \(B\), and \(b=b(n)\ge1\) is a fixed
polynomial bound obtained by padding the random tape. Use an
injective fixed-length encoding of \(Y\). For each output \(y\)
in the support let
\[
  U_y=f_n^{-1}(y),\quad u_y=|U_y|,\quad
  \mu_y=\min_{c\in\bits}\Pr[B\ne c\mid Y=y].
\]
Thus \(\E\mu_Y\le H(B\mid Y)/2=o(1)\). We call the less likely
first bit in \(U_y\) the minority bit, resolving ties arbitrarily.
An inverter for \(f_n\) might always return a minority preimage.

Let \(K\) be the least power of two at least \(b+1\).
On independent uniform inputs \(x\in\bits^b\), a binary
\(b\times b\) matrix \(A\), and a \(\log K\)-bit integer
\(r\in\{0,\ldots,K-1\}\), define
\[
       F_n(x,A,r)=\bigl(f_n(x),A,r,(Ax)_{\le j}\bigr),
       \qquad j=\min(r,b).
\]
The last component is the length-\(j\) prefix over \(\mathbb F_2\),
padded to \(b\) bits. Each \(0\le j\le b\) is represented at least
once.

Given \(y\), choose a single uniform matrix \(A\) and a single
uniform target \(z\in\bits^b\). In decreasing order from \(j=b\)
to zero, run a proposed inverter on the tuple with \(r=j\) and
digest \(z_{\le j}\), using the same padding. Verify each answer
by evaluation of \(F_n\), including input lengths. Return the first
bit of the first valid preimage, or a fair guess if none is found.

\paragraph{A cutoff used only in the proof.}
Fix \(y\) and write \(u=u_y\). Choose
\[
                 j_*=\max\{0,\lfloor\log u\rfloor-6\}.
\]
Then \(u<128\cdot 2^{j_*}\), and if \(j_*>0\) then
\(u\ge64\cdot 2^{j_*}\). At this index, the joint law of
\((A,(AX)_{\le j_*})\) for \(X\) uniform on \(U_y\) has distance
at most \(1/16\) from \((A,z_{\le j_*})\). Here is the calculation.
If \(j_*=0\) the laws agree. Otherwise, for the conditional digest
law \(p_A\) and \(M=2^{j_*}\),
\[
  \E_A\sum_s p_A(s)^2=\frac1u+\left(1-\frac1u\right)\frac1M .
\]
Indeed two distinct inputs collide with probability \(1/M\).
Cauchy--Schwarz now bounds the distance by
\(\tfrac12\sqrt{M\,\E_A\sum_s(p_A(s)-1/M)^2}
 \le\tfrac12\sqrt{M/u}\le1/16\).

Let \(\rho\) be the inverter's failure probability on the true
output distribution. Conditional on \(Y=y\), the failure probability
at \(r=j_*(y)\) on a true digest is at most \(K\) times the failure
averaged over \(r\). Thus the trial at the cutoff with the random
target fails with probability at most \(K\rho+1/16\), averaged over
\(y\). We may imagine running all the trials even after a success.

Because all lengths use the same target, a minority preimage
accepted at any \(j\ge j_*\) must already match its first \(j_*\)
bits. Conditional on \(y,A\), the probability that such a preimage
exists is at most \(u\mu_y/2^{j_*}\le128\mu_y\).
The actual bit is itself in the minority with probability \(\mu_y\).
Consequently the prediction error is at most
\[
                         K\rho+1/16+129\,\E\mu_Y .
\]
If \(\rho<1/(16K)\) infinitely often, the predictor has a constant
advantage infinitely often. Hence every efficient inverter fails
with probability at least \(1/P\) eventually, where \(P=16K\).

\paragraph{Amplification.}
Apply \(F_n\) independently to \(v=nP\) input blocks, obtaining
\(T_n\). Suppose an efficient inverter for the tuple succeeds with
probability at least \(\delta=n^{-c}\) for some positive integer
\(c\) on infinitely many \(n\). At any such length write \(q_i(y)\)
for its probability of success on the whole tuple conditional on
output \(y\) at coordinate \(i\). Let
\[
 E=\{y:q_i(y)<\delta/(2v)\text{ for all }i\},\qquad
 \theta=\Pr[F_n(\text{uniform input})\in E].
\]
The probability of success and some output in \(E\) is at most
\(\delta/2\) by a union bound over the coordinates. By independence,
\((1-\theta)^v\ge\delta/2\), so
\(\theta\le\ln(2/\delta)/v\).

To invert one output, try it in each coordinate, filling the others
by independent evaluations. Run \(\lceil 2nv/\delta\rceil\) fresh
trials per coordinate and verify the returned preimage. Outside
\(E\) the failure probability is at most \(e^{-n}\). Total failure
is at most \(\ln(2/\delta)/v+e^{-n}<1/P\) eventually on the
infinite set, a contradiction.

\paragraph{All lengths.}
Choose a fixed positive integer \(c_0\) so that for every large
\(n\) both lengths of \(T_n\) are at most \(n^{c_0}\).
At input length \(N\), set \(n=\lfloor N^{1/c_0}\rfloor\), apply
\(T_n\) to the prefix of its input length, and pad the result
with zeros to length \(N\). Use the identity at the finitely many
lengths where this does not fit. A valid preimage projects to a
valid preimage for \(T_n\). Given a \(T_n\) challenge, an inverter
can try every \(N\) in \([n^{c_0},(n+1)^{c_0})\), padding and
checking each answer. Thus nonnegligible success on infinitely
many lengths would contradict amplification. The number of trials
and the sum of the advice lengths over this interval are polynomial
in \(n\). All earlier reductions likewise preserve polynomial
advice.
\end{proof}

\section{Why recognizing entire words is harder}\label{app:closure}

Let \(F_{a,k}(A)=1\) if \(A\) contains a complete word.
This is the smallest monotone extension of the positive tests.
The separator in Theorem~\ref{thm:sep} gains its efficiency from
the freedom to accept additional sets. We quantify that freedom.

\begin{proposition}\label{prop:clique}
For \(k\ge1\), a restriction of \(F_{a,k}\) by constants is the
problem of finding a clique through \(2k\) prescribed parts, each
with \(q=2^a\) vertices. Every cross-part edge has a distinct input.
For \(k=k_0\) and \(a\) as in \eqref{eq:parameters}, every binary
monotone circuit for \(F_{a,k}\) has at least \(n^{k-O(1)}\) gates.
\end{proposition}

We first embed the edge variables in the recursive words, using only
constants to fix the other entries. We then identify some of the
surviving variables to transfer the ordinary clique lower bound.

\subsection{A clique restriction}

Describe a restriction by giving each row a list whose entries
are zero, one, or an edge variable. A word is feasible if all its entries equal one on
the given graph. At level \(j\) we maintain the following conditions.
\begin{enumerate}
\item A feasible word specifies one vertex in each of \(2j\) parts
forming a clique. Every such choice is realized by a feasible word.
\item Each part has two designated rows with lists containing only constants.
On feasible words the symbol in either row decodes to the chosen
vertex of this part. All designated rows are distinct.
\item Each edge variable occurs in exactly one entry of the lists.
\end{enumerate}
At level zero take all entries equal to one, with no parts and no
designated rows. The empty clique initializes the induction.

In the step to level \(j\ge1\), write \(i_*\) for the last outer
row. Constrain only the blocks \((i_*,h)\), leaving the rest full.
The last outer symbol can be arbitrary. Restrict it to
\[
                u=x_0+qx_1,\qquad 0\le x_0,x_1<q ,
\]
so it specifies one vertex in each of two new parts. There is room
because \(M_{j-1}\ge q^2\). Use the old instance on the inner word
\(V_{i_*}\), writing \(v=(V_{i_*})_h\) and \(L_h(v)\) for its old
list entry.

In block \(h\) prescribe masks \(R=f_h(u)\), \(S=g_h(v)\).
For each ordinary row \(R_d\) allow precisely the symbols
\(4u+2 f_h(u)_d\) for \(0\le u<q^2\), and on \(S_d\) allow
\(4v+2g_h(v)_d\) for all old symbols \(v\).
An allowed entry initially has value one and may be replaced by
an edge variable or an old list entry below. All disallowed entries
have value zero. The child symbols are part of the address, so
for fixed child symbols these lists force the prescribed masks.

\begin{itemize}
\item In the two designated rows of each old part, indexed by
\(c=0,1\), let \(y\) be the old vertex decoded from \(v\).
Extend the decoder arbitrarily to unused symbols. In the block
for row \(c\) put \(f_h(u)=x_c\) and \(g_h(v)=qy\).
The bit ranges are disjoint. At final address \(x+qy\) put the
edge variable between vertex \(x\) of new part \(c\) and vertex
\(y\) of this old part. Set all addresses outside \([0,q^2)\)
to zero.
\item In every other block of the constrained strip take both masks
zero and leave the final list full.
\item In the first block of the strip, replace the allowed entries
at \(R_0\) by the internal edge of the two new parts indexed by
\(u\). In \emph{every} block of the strip, replace the allowed
entries at \(S_0\) by \(L_h(v)\).
\end{itemize}

The \(S_0\) rows transmit each old entry exactly once. The final
rows of the designated blocks check all the new cross edges,
and the test at \(R_0\) checks the remaining edge. Any feasible
word therefore gives a clique. Conversely, given a clique choose the indicated
outer last symbol, realize the old clique in its inner word, and
set the masks as prescribed. All unconstrained blocks can be
filled freely.

To retain the designated rows, observe that bit \(2a\) of each
prescribed mask is zero, since all mask values are below \(q^2\),
and this coordinate exists because \(\ell_j\ge2a+2\). For each
old designated row \(h\) take the row \(S_{2a}\) in its block.
Its symbol is \(4v\), so division by four recovers the old
decoder's input. Use \(R_{2a}\) in the first four blocks of the
strip to designate two rows per new part. Their symbols are \(4u\),
and \(w_{j-1}\ge5\). The designated rows are distinct and their lists contain only constants.
This completes the restriction.

\subsection{Transferring the clique lower bound}

Put \(r=2k\). Given a graph on \(q\) vertices with edge variables
\(X_{\{x,y\}}\), make a copy of the vertex set in each of the \(r\)
parts. For distinct parts \(i,j\) substitute
\[
             E_{(i,x),(j,y)}=
               \begin{cases}
                 0 & \text{if }x=y,\\
                 X_{\{x,y\}} & \text{if }x\ne y .
               \end{cases}
\]
The zero entries force a transversal clique to use distinct
vertices. The other entries force them to be pairwise adjacent.
Conversely, any \(r\)-clique can be assigned bijectively to the
parts. Reusing an input variable costs no gates. Thus a circuit
for \(F_{a,k}\) yields one of at most the same size for ordinary
\(r\)-clique on \(q\) vertices.

Alon and Boppana \cite[Theorem~3.16]{AB}, building on Razborov's
approximation method \cite{Raz}, show that for
\(3\le r\le\tfrac14\log q\) every such monotone Boolean circuit
has at least
\[
                     \left(\frac{q}{8r^2 e^r\log q}\right)^r
\]
AND gates. The range includes our growing \(r\). Indeed, for
\(k=k_0\) we have \(r=O(\log\log q)\), so
\[
       r\log(8r^2e^r\log q)
          =O(r^2+r\log\log q)=o(\log q).
\]
The bound is therefore \(q^{2k-o(1)}\). By
\eqref{eq:parameters}, \(2a/\log n=1-O(1/t)\) and \(k=O(t)\).
Thus \(q^{2k-o(1)}=n^{k-O(1)}\), proving
Proposition~\ref{prop:clique}.
\hfill\(\square\)

For broader ranges of clique sizes see Cavalar, Kumar and Rossman
\cite{CKR}. Bergamo \cite[Proposition~2.1]{Bergamo} also gives
a bound of \(q^{r-o(1)}\) in our range for binary monotone real
circuits separating graphs containing an \(r\)-clique from
\((r-1)\)-colorable graphs. This follows by taking \(N=q\),
clique size \(r\), and \(c=r-1\) colors in that proposition.

\end{document}